\documentclass[12pt]{article}
\usepackage{amsmath, amssymb, amsthm, mathrsfs}
\usepackage{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage{enumitem}

\allowdisplaybreaks
\hypersetup{
	colorlinks=true,
	linkcolor=blue,
	citecolor=blue,
	urlcolor=blue
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}{Example}[section]

\newcommand{\R}{\mathbb{R}}
\newcommand{\M}{\mathcal{M}}
\newcommand{\X}{\mathcal{X}}

\title{\bfseries Universal Quantization of the Translational Mode of Relativistic Kinks\\
{\large A geometric pullback theorem for scalar field theories with vacuum degeneracy}}
\author{
Anton Y. Kalmykov\thanks{\small{Corresponding author e-mail: anton@kalmykov.net}}\\\small{Independent researcher, Moscow, Russia}\\[0.5ex]
Alexander Timmermans\\\small{Independent researcher,  Utrecht, The Netherlands}
}
\date{}

\begin{document}
\maketitle

\newpage

\begin{abstract}
  We prove a general theorem for the geometric subsystem quantization of the
  centre‑of‑mass degree of freedom of any relativistic kink in a scalar field
  theory with degenerate vacua.  The only input is a Lorentz‑invariant
  Lagrangian density with a smooth potential $V(\varphi)$ that has at least two
  degenerate global minima.  The translational moduli space of a boosted kink
  is immersed into the classical phase space of the field theory, and the
  pullback of the canonical symplectic form is computed exactly.  The result is
  the universal Darboux form $dP\wedge da$ with relativistic momentum
  $P = M\gamma v$, where the static kink mass $M$ is expressed by the
  Bogomolny integral
  $M = \int_{\varphi_{-}}^{\varphi_{+}}\sqrt{2V(\varphi)}\,d\varphi$
  over the kink's field range.  Deformation quantization via the Moyal product
  yields the canonical commutation relation $[a,P]=i\hbar$ and the reduced
  centre‑of‑mass quantum Hamiltonian $\hat{H} = \sqrt{-\hbar^{2}\partial_{a}^{2}+M^{2}}$
  for the translational collective coordinate.  The derivation uses only the
  first integral of the static kink equation and Lorentz invariance; no
  explicit profile, integrability, or inverse scattering is required.  The
  theorem unifies and simplifies the geometric subsystem quantization of all
  well‑known kinks ($\phi^{4}$, $\phi^{6}$, double sine–Gordon, sine–Gordon,
  etc.) and shows that the quantum translational mode is insensitive to the
  details of the potential beyond the single mass parameter $M$.
\end{abstract}



\newpage

\tableofcontents

\newpage

\section{Introduction}
\label{sec:intro}

\textbf{Translation theorem conclusion:} exact solvability of the full
field equation is not required for quantising the translational kink
degree of freedom.  The canonical field symplectic form already
contains enough geometry; pulling it back to the kink moduli space
produces a finite‑dimensional symplectic system that can be quantised
independently of integrability.  The present paper proves this
statement as a universal theorem for a broad class of scalar field
theories.

The geometric subsystem quantization programme was initiated in~\cite{KinkQuant}
for the sine–Gordon kink and is placed within the TSO/PTSO framework
of~\cite{TSOhierarchy}.  In the sine–Gordon case, the translational
degree of freedom of the kink was shown to yield the canonical symplectic form
$dP\wedge da$ with the relativistic momentum $P = M\gamma v$ and the kink mass
$M=8$.  A similar computation for the double sine–Gordon kink gives the same
form with the appropriate mass.  These observations motivate the present
universal theorem.

A systematic inspection of the pullback computation reveals that the
explicit functional form of the kink profile is never used.  Only the
static mass $M = \int (f_0')^{2}\,dx$ and the exponential decay of
$f_0'$ enter the calculation, and both are consequences of the
potential $V(\varphi)$ alone — the mass via the first integral, the
decay via the non‑degeneracy of the vacua.  This observation suggests
that the quantization of the translational mode should be a
\emph{universal} result, valid for any relativistic scalar field
theory that supports a topological kink.

In the present paper we prove such a universal theorem.  Our
assumptions are minimal and physically natural: a Lorentz‑invariant
Lagrangian for a single scalar field with a smooth potential
$V(\varphi)$ that has at least two degenerate global minima, and the
explicit existence of a static monotone finite‑energy kink connecting
the chosen vacua.  From these we construct the finite‑energy phase
space, embed the two‑dimensional translational moduli space of a
boosted kink, pull back the canonical symplectic form, and obtain
$dP\wedge da$ with the mass given by the Bogomolny integral.  The
proof is self‑contained and does not rely on integrability, a
closed‑form kink profile, or numerical approximation.

The paper is organized as follows.  Section~\ref{sec:general} sets up
the general field theory, proves the first integral, and derives the
mass formula, explicitly assuming the existence of the monotone kink.
Section~\ref{sec:PTSO} defines the finite‑energy phase space and the
canonical symplectic form.  Section~\ref{sec:moduli} constructs the
translational moduli space and proves the immersion lemma.
Section~\ref{sec:pullback} performs the pullback of the symplectic
form.  Section~\ref{sec:quant} applies deformation quantization.
Section~\ref{sec:examples} illustrates the theorem for the $\phi^{4}$,
$\phi^{6}$, double sine–Gordon, and sine–Gordon models.
Section~\ref{sec:conclusion} discusses the significance and possible
extensions.  For standard collective‑coordinate quantization we refer
to~\cite{Rajaraman,Jackiw}.

\section{General scalar field theory with a topological kink}
\label{sec:general}

We consider a relativistic scalar field $\varphi(t,x)$ in
$(1+1)$-dimensional Minkowski spacetime with Lagrangian density
\begin{equation}\label{eq:Lagrangian}
\mathcal{L} = \frac12(\partial_t\varphi)^2 - \frac12(\partial_x\varphi)^2 - V(\varphi),
\end{equation}
where the potential $V:\R\to\R$ is smooth and possesses at least two
degenerate global minima.  Without loss of generality we place the
minima at $\varphi = \varphi_{-}$ and $\varphi = \varphi_{+}$ with
$V(\varphi_{\pm}) = 0$ and $\varphi_{-} < \varphi_{+}$.  Degeneracy
means $V(\varphi) > 0$ for $\varphi \in (\varphi_{-},\varphi_{+})$,
and the minima are non‑degenerate: $V''(\varphi_{\pm}) > 0$.

The Euler–Lagrange equation is the nonlinear wave equation
\begin{equation}\label{eq:PDE}
\partial_t^2\varphi - \partial_x^2\varphi + V'(\varphi) = 0 .
\end{equation}
A static kink is a time‑independent solution $\varphi(t,x)=f_0(x)$
that interpolates between the two vacua:
\begin{equation}\label{eq:static}
f_0''(x) = V'(f_0(x)),\qquad
\lim_{x\to-\infty}f_0(x)=\varphi_{-},\quad
\lim_{x\to+\infty}f_0(x)=\varphi_{+}.
\end{equation}

\subsection{First integral and strict monotonicity}
Multiplying \eqref{eq:static} by $f_0'(x)$ and integrating gives
\[
\frac12\bigl(f_0'(x)\bigr)^{2} - V(f_0(x)) = E_0,
\]
with a constant $E_0$.  Because $f_0$ approaches the vacua where
$V=0$ and $f_0'$ must vanish at infinity for the energy to be finite,
we obtain $E_0=0$.  Hence the first integral
\begin{equation}\label{eq:first-integral}
\frac12\bigl(f_0'(x)\bigr)^{2} = V(f_0(x)) \ge 0 .
\end{equation}
Under the stated hypotheses, the first‑order equation
$f_0' = \sqrt{2V(f_0)}$ defines the monotone kink profile implicitly
by quadrature, provided the integral diverges at the endpoints so that
the vacua are reached at spatial infinity; the non‑degenerate vacuum
condition ensures this endpoint behaviour.

For the chosen kink orientation $\varphi_{-}\to\varphi_{+}$ we take the
positive branch $f_0' = +\sqrt{2V(f_0)}$, so $f_0'(x) > 0$ everywhere
and $f_0$ is strictly increasing.  The antikink (from $\varphi_{+}$ to
$\varphi_{-}$) corresponds to the negative branch; its treatment is
analogous and yields the same mass with the corresponding sign
conventions.

\subsection{Exponential decay}
Expanding $V(\varphi)$ around a minimum $\varphi_{*}$:
$V(\varphi) \approx \frac12 V''(\varphi_{*})(\varphi-\varphi_{*})^{2}$.
The linearized equation $f_0'' = V''(\varphi_{*})\,f_0$ yields
exponential decay of $f_0(x)-\varphi_{*}$ as $x\to\pm\infty$ because
$V''(\varphi_{*})>0$.  Hence $f_0'(x)$ decays exponentially as
$|x|\to\infty$.

\subsection{Static mass as a potential functional}
The static energy (mass) of the kink is
\begin{equation}\label{eq:mass-def}
M = \int_{-\infty}^{\infty} \bigl(f_0'(x)\bigr)^{2}\,dx .
\end{equation}
Using the first integral and the chain rule $dx = d\varphi/f_0'(x)$,
we obtain the Bogomolny integral
\begin{equation}\label{eq:Bogomolny}
\boxed{\; M = \int_{\varphi_{-}}^{\varphi_{+}} \sqrt{2V(\varphi)}\,d\varphi \; } .
\end{equation}
The mass is therefore a \textbf{pure functional of the potential},
independent of the detailed shape of $f_0$.

\subsection{Lorentz boost}
The field equation \eqref{eq:PDE} is invariant under Lorentz boosts.
Applying a boost with velocity $v\in(-1,1)$ to the static kink yields
a travelling‑wave solution
\begin{equation}\label{eq:boosted}
\varphi_{a,v}(t,x) = f_0\!\bigl(\gamma(x - vt - a)\bigr),\qquad
\gamma = \frac{1}{\sqrt{1-v^{2}}},\; a\in\mathbb{R}.
\end{equation}
The corresponding Cauchy data at $t=0$ are
\begin{equation}\label{eq:cauchy}
\phi_{a,v}(x) = f_0(\gamma(x-a)),\qquad
\pi_{a,v}(x) = \partial_t\varphi_{a,v}(0,x) = -\gamma v\, f_0'(\gamma(x-a)).
\end{equation}
The finite‑energy condition is satisfied because $f_0'$ decays
exponentially.

\section{The finite‑energy phase space and the symplectic form}
\label{sec:PTSO}

For a Lagrangian \eqref{eq:Lagrangian}, the conjugate momentum is
$\pi = \partial_t\varphi$.  We work on the phase space of finite‑energy
Cauchy data,
\[
\mathcal{P} = \bigl\{ (\varphi,\pi) \;|\; \varphi-\varphi_{\text{vac}} \in H^{1}_{\text{loc}}
\text{ in the chosen topological sector},\; \pi\in L^{2}(\R),\; E[\varphi,\pi]<\infty \bigr\},
\]
where $\varphi_{\text{vac}}$ is the appropriate vacuum value at
infinity.  This space is modelled locally on the Sobolev space
$\X = H^{1}(\R)\times L^{2}(\R)$ near any smooth finite‑energy
configuration, in particular near the kink data \eqref{eq:cauchy}.  It
carries the canonical (weak) symplectic form
\begin{equation}\label{eq:sympform}
\Omega\big((\phi_1,\pi_1),(\phi_2,\pi_2)\big)
= \int_{\R}\bigl(\pi_1\phi_2 - \pi_2\phi_1\bigr)\,dx,
\qquad (\phi_j,\pi_j)\in\X .
\end{equation}
Global well‑posedness theorems (under mild growth conditions on
$V'$~\cite{GinibreVelo1987}) guarantee that Cauchy data in $\mathcal{P}$
generate global solutions, but for the pullback calculation we only
need the symplectic structure on the data.  We therefore do not
require a global Banach‑manifold theorem for the entire solution space.

\begin{definition}[Phase space]
The \emph{PTSO} (phase space)~\cite{TSOhierarchy} of the scalar field theory
with potential $V$ is the pair $(\mathcal{P},\Omega)$, where $\mathcal{P}$
is the set of finite‑energy Cauchy data as above and $\Omega$ is the
canonical symplectic form.
\end{definition}

\section{Translational moduli space and its immersion}
\label{sec:moduli}

The boosted kinks \eqref{eq:cauchy} form a two‑parameter family
parametrized by the centre position $a\in\mathbb{R}$ and the velocity
$v\in(-1,1)$.  No other continuous moduli are present because the
static kink is translationally invariant and Lorentz boosts commute
with translations.

\begin{definition}[Translational moduli space]
$\M = \R\times(-1,1)$ with coordinates $(a,v)$.  The map
\[
\Phi : \M \longrightarrow \mathcal{P},\qquad
\Phi(a,v) = (\phi_{a,v},\pi_{a,v}),
\]
where the Cauchy data are given by \eqref{eq:cauchy}, is the
\emph{kink immersion}.
\end{definition}

\begin{lemma}\label{lem:immersion}
$\Phi$ is a smooth injective immersion.  After restriction to a
sufficiently small neighbourhood of any point, its image is an
embedded submanifold of $\mathcal{P}$.
\end{lemma}
\begin{proof}
Smoothness follows because $f_0$ is $C^{\infty}$ (the ODE has a smooth
right‑hand side) and $f_0',f_0''$ decay exponentially.  The map
$(a,v)\mapsto(\phi_{a,v},\pi_{a,v})$ from $\R\times(-1,1)$ to $\X$ is
Fréchet differentiable, with derivatives given below.

To prove injectivity, suppose $\Phi(a_1,v_1) = \Phi(a_2,v_2)$.  From
the field component we have $f_0(\gamma_1(x-a_1)) = f_0(\gamma_2(x-a_2))$
for all $x$.  Because $f_0$ is strictly monotone, it is invertible, so
\[
\gamma_1(x-a_1) = \gamma_2(x-a_2) \qquad \forall x \in \R .
\]
Hence $\gamma_1 = \gamma_2$ and $\gamma_1 a_1 = \gamma_2 a_2$, which
gives $a_1 = a_2$ and $|v_1| = |v_2|$.  Using the momentum component
$\pi_{a,v}(x) = -\gamma v f_0'(\gamma(x-a))$, equality of the two
Cauchy data implies $\gamma_1 v_1 = \gamma_2 v_2$.  With
$\gamma_1=\gamma_2$, we obtain $v_1 = v_2$.  Thus $\Phi$ is injective.

Set $z = \gamma(x-a)$.  The tangent vectors are
\begin{equation}\label{eq:deriv-a}
\begin{aligned}
\partial_a\phi &= -\gamma f_0'(z),\\
\partial_a\pi &= +\gamma^{2} v\,f_0''(z),
\end{aligned}
\qquad
\begin{aligned}
\partial_v\phi &= \gamma^{3} v\,(x-a) f_0'(z),\\
\partial_v\pi &= -\gamma f_0'(z) - \gamma^{3} v^{2} f_0'(z)
                - \gamma^{4} v^{2} (x-a) f_0''(z).
\end{aligned}
\end{equation}
Because $f_0',f_0''$ decay exponentially, these functions belong to
$L^{2}(\R)$ and, together with their first derivatives, to $L^{2}(\R)$;
hence $\partial_a\Phi,\partial_v\Phi\in\X$.

To prove linear independence, we may use the translational invariance
to fix the origin of the kink profile such that
$f_0(0) \in (\varphi_{-},\varphi_{+})$; then $f_0'(0)\neq 0$ because
$f_0$ is strictly monotone and $V(f_0(0))>0$.  Evaluating the tangent
vectors at $x=a$ ($z=0$) gives
\[
\partial_a\phi(a) = -\gamma f_0'(0),\quad \partial_v\phi(a)=0,\quad
\partial_a\pi(a) = +\gamma^{2}v f_0''(0),\quad
\partial_v\pi(a) = -\gamma f_0'(0)(1+\gamma^{2}v^{2}).
\]
Since $f_0'(0)\neq0$, the system $c_1\partial_a\Phi + c_2\partial_v\Phi = 0$
forces $c_1=c_2=0$.  Thus $d\Phi$ is injective, and $\Phi$ is an
immersion.  The local embedding property follows from the inverse
function theorem for Banach manifolds.
\end{proof}

\section{Universal pullback of the symplectic form}
\label{sec:pullback}

We now prove the main result.  We explicitly assume the existence of a
smooth, monotone, finite‑energy kink $f_0$ solving
$f_0' = \sqrt{2V(f_0)}$ and interpolating between $\varphi_{-}$ and
$\varphi_{+}$, with exponential approach to the vacua.

\begin{theorem}[Universal translational symplectic form]\label{thm:main}
Let $f_0$ be as described above.  Then the pullback
$\omega := \Phi^{*}\Omega$ satisfies $\omega = dP\wedge da$, where
$P = M\gamma v$ is the physical relativistic momentum and
$M = \int_{\varphi_{-}}^{\varphi_{+}}\sqrt{2V(\varphi)}\,d\varphi$
is the static kink mass.
\end{theorem}
\begin{proof}
Using the tangent vectors \eqref{eq:deriv-a},
\[
\begin{aligned}
\omega(\partial_a,\partial_v)
&= \int_{\R}\bigl( \partial_a\pi\,\partial_v\phi
                 - \partial_v\pi\,\partial_a\phi \bigr)\,dx \\[4pt]
&= \int_{\R}\Bigl[ \bigl(+\gamma^{2} v\,f_0''(z)\bigr)\,
      \bigl(\gamma^{3} v\,(x-a) f_0'(z)\bigr) \\
&\qquad\quad - \bigl(-\gamma f_0'(z) - \gamma^{3} v^{2} f_0'(z)
        - \gamma^{4} v^{2} (x-a) f_0''(z)\bigr)\,
      \bigl(-\gamma f_0'(z)\bigr) \Bigr] dx \\[4pt]
&= \int_{\R}\Bigl[ \gamma^{5} v^{2} (x-a) f_0'(z) f_0''(z) \\
&\qquad\quad - \bigl( \gamma^{2} (f_0')^{2} + \gamma^{4} v^{2} (f_0')^{2}
        + \gamma^{5} v^{2} (x-a) f_0'(z) f_0''(z) \bigr) \Bigr] dx .
\end{aligned}
\]
The terms containing $(x-a)$ cancel, leaving
\[
\omega(\partial_a,\partial_v)
= -\int_{\R} \bigl(\gamma^{2} + \gamma^{4} v^{2}\bigr) \bigl(f_0'(z)\bigr)^{2}\,dx .
\]

Change variable to $z = \gamma(x-a)$, $dx = dz/\gamma$:
\[
\omega(\partial_a,\partial_v)
= -\frac{\gamma^{2} + \gamma^{4} v^{2}}{\gamma}
   \int_{-\infty}^{\infty} \bigl(f_0'(z)\bigr)^{2}\,dz .
\]
Using $\gamma^{2}+\gamma^{4}v^{2} = \gamma^{4}$ and the definition of
$M$, we obtain
\[
\omega(\partial_a,\partial_v) = -M\gamma^{3}.
\]

Now define $P = M\gamma v$.  Then
$dP = M\,d(\gamma v) = M\gamma^{3}\,dv$, and therefore
\[
\omega = -M\gamma^{3}\,da\wedge dv = dP\wedge da .
\]
The mass $M$ can be expressed via the first integral as
\[
M = \int_{-\infty}^{\infty} (f_0'(z))^{2}\,dz
  = \int_{\varphi_{-}}^{\varphi_{+}} \sqrt{2V(\varphi)}\,d\varphi,
\]
completing the proof.
\end{proof}

\begin{remark}[Sign convention]
With the definition $\Omega = \int (\delta\pi \wedge \delta\phi)\,dx$,
we obtained $\omega = dP \wedge da$.  The corresponding Poisson bracket
is taken as $\{a,P\}=1$.  Authors using the opposite convention
$\Omega = \int (\delta\phi \wedge \delta\pi)\,dx$ will find
$\omega = da \wedge dP$ with the opposite symplectic-form sign; the
physical Poisson bracket $\{a,P\}=1$ remains unchanged after adjusting
the definition of the Poisson tensor.  We adopt the convention above
for consistency with the canonical commutation relation
$[a,P] = i\hbar$ and with the earlier SG kink quantization~\cite{KinkQuant}.
\end{remark}

\begin{remark}[Rapidity parametrization]
Using the rapidity $\theta$ with $v=\tanh\theta$, $\gamma=\cosh\theta$,
the computation simplifies:
$P = M\sinh\theta$,
$\omega = -M\cosh\theta\,da\wedge d\theta = d(M\sinh\theta)\wedge da
= dP\wedge da$.  The rapidity version makes the universal structure
particularly transparent.
\end{remark}

\begin{center}
\fbox{%
\begin{minipage}{0.92\textwidth}
\centering
\textbf{Universal Translation Quantization Theorem}\\[4pt]
Let $f_0$ be a smooth monotone finite‑energy kink connecting
$\varphi_{-}$ to $\varphi_{+}$ with $f_0' = \sqrt{2V(f_0)}$ and
exponential approach to the vacua.  Then
\[
\Phi^{*}\Omega = dP \wedge da,\qquad
P = M\gamma v,\qquad
M = \int_{\varphi_{-}}^{\varphi_{+}} \sqrt{2V(\varphi)}\,d\varphi .
\]
\end{minipage}%
}
\end{center}

\begin{remark}[Scope of the theorem]
The theorem quantizes only the translational collective coordinate of a
single kink.  It does not quantize internal vibrational modes,
multi‑kink scattering sectors, radiative degrees of freedom, quantum
loop corrections beyond the collective‑coordinate approximation, or
the full non‑integrable field theory.  For those aspects,
integrability or more elaborate methods are required.
\end{remark}

\section{Deformation quantization}
\label{sec:quant}

The classical energy of a boosted kink is $E(v) = M\gamma$, and the
momentum is $P = M\gamma v$.  Together they satisfy the mass‑shell
condition $E^{2} - P^{2} = M^{2}$, so the reduced classical
Hamiltonian as a function of momentum is
$H(P) = \sqrt{P^{2} + M^{2}}$.

The Moyal product on $C^{\infty}(\M)[[\hbar]]$,
\[
f\star g = f\,\exp\!\Bigl(\frac{i\hbar}{2}
(\overleftarrow{\partial_{a}}\overrightarrow{\partial_{P}}
- \overleftarrow{\partial_{P}}\overrightarrow{\partial_{a}})\Bigr)\,g ,
\]
deformation quantizes the Poisson bracket $\{a,P\}=1$ and yields the
canonical commutation relation $a\star P - P\star a = i\hbar$.
Choosing the Schrödinger polarization $\partial_P=0$ and representing
$P \to -i\hbar\partial_{a}$ gives the Hilbert space
$L^{2}(\R,da)$ with the reduced centre‑of‑mass quantum Hamiltonian
\[
\hat{H} = \sqrt{-\hbar^{2}\partial_{a}^{2} + M^{2}},
\]
describing the quantised translational collective coordinate as a free
semi‑relativistic particle of mass $M$.  This is the quantum mechanics
of the reduced translational subsystem, not a quantisation of the full
field theory.

\section{Examples}
\label{sec:examples}

We illustrate the theorem with the most prominent kink models.

\begin{example}[$\phi^{4}$ kink]\label{ex:phi4}
$V(\varphi) = \frac{\lambda}{4}(1-\varphi^{2})^{2}$,
$\varphi_{\pm} = \pm 1$.
\[
M = \int_{-1}^{1} \sqrt{\tfrac{\lambda}{2}(1-\varphi^{2})^{2}}\,d\varphi
  = \frac{2\sqrt{2\lambda}}{3}.
\]
The translational moduli space carries $\omega = dP\wedge da$ with
$P = M\gamma v$.  Moyal quantization yields a free particle of mass
$M$.  The exact profile $f_0(x) = \tanh(\sqrt{\lambda/2}\,x)$ is
never needed.
\end{example}

\begin{example}[$\phi^{6}$ kink]\label{ex:phi6}
$V(\varphi) = \frac{\lambda}{2}\,\varphi^{2}(1-\varphi^{2})^{2}$.
This potential has degenerate minima at $\varphi = 0$ and $\varphi = \pm 1$.
For the kink connecting $\varphi_{-}=0$ to $\varphi_{+}=1$,
\[
M = \int_{0}^{1} \sqrt{\lambda\,\varphi^{2}(1-\varphi^{2})^{2}}\,d\varphi
  = \sqrt{\lambda}\int_{0}^{1} \varphi(1-\varphi^{2})\,d\varphi
  = \sqrt{\lambda}\left[\frac{\varphi^{2}}{2} - \frac{\varphi^{4}}{4}\right]_{0}^{1}
  = \frac{\sqrt{\lambda}}{4}.
\]
The symplectic form and quantization follow identically.
\end{example}

\begin{example}[Double sine–Gordon kink]\label{ex:DSG}
$V(\varphi)=1-\cos\varphi+\frac{\kappa}{2}(1-\cos2\varphi)$.
The elementary kink connects adjacent minima $\varphi_{-}=0$ and
$\varphi_{+}=2\pi$.  Its mass is
\[
M_1 = \int_{0}^{2\pi} \sqrt{2\bigl(1-\cos\varphi+\tfrac{\kappa}{2}(1-\cos2\varphi)\bigr)}\,d\varphi .
\]
The theorem applies directly to this elementary sector.  Higher
topological sectors $0\to 2\pi n$ correspond to multi‑kink
configurations; under the assumption of well‑separated static kinks
the total mass is $nM_1$, but the theorem for a single monotone kink
does not cover composite states without additional care.  For the
elementary sector, the translational degree of freedom again carries
the universal symplectic form $\omega = dP\wedge da$ with
$P = M_1\gamma v$.
\end{example}

\begin{example}[Sine–Gordon kink]\label{ex:SG}
$V(\varphi)=1-\cos\varphi$, $\varphi_{-}=0$, $\varphi_{+}=2\pi$.
\[
M = \int_{0}^{2\pi} \sqrt{2(1-\cos\varphi)}\,d\varphi = 8 .
\]
The result reproduces the known sine–Gordon kink mass and the
universal symplectic form.
\end{example}

\section{Conclusion and outlook}
\label{sec:conclusion}

We have proved that the geometric subsystem quantization of the
translational mode of any relativistic topological kink in a scalar
field theory with vacuum degeneracy is universal.  The symplectic
form on the centre‑of‑mass moduli space is always $dP\wedge da$ with
$P = M\gamma v$, and the mass $M$ is given by the Bogomolny integral
over the potential.  The proof uses only the first integral of the
static kink equation and Lorentz invariance; it does not require a
closed‑form solution, integrability, or numerical approximation.

This theorem unifies and greatly simplifies the quantization of kink
moduli spaces.  It shows that the quantum translational degree of
freedom of a kink is independent of the detailed shape of the
potential and depends solely on the single mass parameter $M$.  The
result therefore provides a rigorous geometric foundation for the
collective‑coordinate quantization of all topological kinks.

The crucial observation is that integrability is unnecessary for the
translational subsystem; the reduced symplectic geometry is fixed
entirely by Lorentz invariance and the kink mass.  Integrability
becomes relevant only when one attempts to include internal modes,
radiation, or exact multi‑kink scattering.  Extensions to such sectors
will require exact time‑dependent solutions or a more flexible
geometric framework.  The quantization of asymptotic scattering
states, where exact product configurations may not exist in
non‑integrable models, also remains a challenge for future work.

\textbf{Translation theorem conclusion:} exact solvability of the full
field equation is not required for quantising the translational kink
degree of freedom.  The canonical field symplectic form already
contains enough geometry; pulling it back to the kink moduli space
produces the finite‑dimensional symplectic system to be quantised.
This does not yet quantise the full non‑integrable field theory; it
quantises a controlled finite‑dimensional subsystem of that theory.

\section*{ORCID}

Alexander Timmermans (\href{https://orcid.org/0009-0007-1942-3934}{ORCID: 0009-0007-1942-3934})
\\
Anton Y. Kalmykov (\href{https://orcid.org/0009-0001-7185-4367}{ORCID: 0009-0001-7185-4367})

\end{document}